\documentclass[10pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=29mm,top=24mm,bottom=24mm]{geometry}
\usepackage{fancyhdr}
\newcommand{\sectiontitle}[1]{\par\medskip\centerline{\bfseries #1}\par\medskip\nobreak}
\newcommand{\statement}[2]{\par\medskip\noindent\textsc{#1.}\enspace---\enspace\emph{#2}\par\nobreak}
\newcommand{\dem}{\noindent\textit{Proof.}\enspace---\enspace}
\newcommand{\form}[2]{\begin{equation}#2\tag{#1}\end{equation}}
\newcommand{\refitem}[2]{\par\noindent\hangindent=1.6em\small [#1]\enspace #2\par}
\begin{document}
\thispagestyle{plain}
\begin{center}
\large\bfseries A Counterexample to Yau's conjecture on bounded pseudonconvex homogeneous domains
\end{center}
\begin{abstract}
We construct a bounded pseudoconvex domain in $\mathbb{C}^4$ whose Bergman metric is complete and has Ricci tensor equal to the negative of the metric. We compute its Bergman kernel by integration over elliptic sections. The curvature operators on the symmetric squares of the tangent spaces have varying spectra. In particular, the group of holomorphic automorphisms is not transitive. This provides a counterexample to Yau's conjecture that any bounded pseudoconvex domain with a complete Bergman metric which is Kähler-Einstein would be homogeneous.
\end{abstract}

\sectiontitle{\S 1. The domain}
Let $\mathbb{D}$ and $\mathbb{H}$ denote the unit disc and the upper half-plane. In coordinates $(z,u,v,w)$, put $y=\operatorname{Im}v$ and, for $z\in\mathbb{D}$, set
\form{1}{P=1-|z|^2,\quad F(z,u)=\frac{|u|^2+\operatorname{Re}(\bar{z}u^2)}{P},\quad A=y-F(z,u),\quad B=P^{3/2}-|w|^2.}
Consider the domain and the mapping
\form{2}{D=\{(z,u,v,w)\in\mathbb{C}^4:z\in\mathbb{D},\ A>0,\ B>0\},}
\[\Phi(z,u,v,w)=\left(z,\frac{u}{v+i},\frac{v-i}{v+i},w\right).\]

\statement{Theorem}{The image $\Omega=\Phi(D)$ is a bounded pseudoconvex domain. Its Bergman metric $g$ is complete and satisfies $\operatorname{Ric}(g)=-g$. The group $\operatorname{Aut}(\Omega)$ does not act transitively.}

The homogeneity question is stated in [1] and [2]. No regularity of the boundary is assumed here.

\statement{Lemma 1}{$D$ is convex and $\Phi$ maps it biholomorphically onto a bounded domain.}
\dem Completing the square gives
\[
 F(z,u)=\max_{b\in\mathbb{C}}\left(2\operatorname{Re}(\bar{b}u)-|b|^2+\operatorname{Re}(\bar{z}b^2)\right).
\]
The maximum is attained at $b=(u+z\bar{u})/P$. Thus $F$ is convex, being a supremum of real affine functions. The inequality $B>0$ amounts to $|z|^2+|w|^{4/3}<1$. This proves convexity. Since $F\geq |u|^2/(1+|z|)$, one has
\[
 y>0,\qquad \left|\frac{u}{v+i}\right|^2<\frac{2y}{(1+y)^2}\leq\frac{1}{2}.
\]
The inverse of $\Phi$ on its image is holomorphic. Thus $\Omega$ is bounded and Stein, hence pseudoconvex. \qed

\statement{Lemma 2}{The Bergman metric of $D$ is complete.}
\dem The bounded realization ensures existence of the metric. Every holomorphic map of $D$ into a half-plane decreases distances from the Bergman metric to the Poincar\'e metric, normalized on $\mathbb{D}$ by $|d\zeta|/(1-|\zeta|^2)$. Indeed, after moving the image of the point to zero in the disc, multiply the resulting function by the normalized kernel vector and apply the extremal formula for the Bergman metric.

For a Bergman Cauchy sequence, the projection to $v$ therefore converges in $\mathbb{H}$. The bound $|u|^2<2y$ gives a Euclidean convergent subsequence. At any boundary limit a supporting real hyperplane supplies a complex affine map to a half-plane taking the limit to its boundary. This contradicts Poincar\'e completeness. The limit lies in $D$, which proves the assertion. \qed
\newpage
\sectiontitle{\S 2. Restriction of the kernel to a slice}
Let $dV$ denote Lebesgue measure, $dA$ planar area, and $K_D(p)$ the diagonal value of the Bergman kernel of $D$. Write
\[
 S=\{(0,0,v,w):v\in\mathbb{H},\ w\in\mathbb{D}\}.
\]

\statement{Proposition 1}{For $p=(0,0,v,w)\in S$, one has}
\form{3}{K_D(p)=\frac{3}{2\pi^4}\,y^{-3}(1-|w|^2)^{-3}.}

\dem The transformations
\form{4}{R_\theta(z,u,v,w)=(e^{2i\theta}z,e^{i\theta}u,v,w),\qquad \theta\in\mathbb{R},}
preserve $D$ and its volume. Their common fixed point set is $S$. Recall the extremal characterization
\[
 K_D(p)=\sup\left\{|f(p)|^2:f\in\mathcal{O}(D),\ \int_D |f|^2\,dV\leq 1\right\}.
\]
For $p\in S$, replacing $f$ by its mean under (4) preserves $f(p)$ and does not increase its norm. In the Taylor expansion with respect to $z,u$, the monomial $z^j u^k$ has weight $2j+k$. Thus the mean equals $f(0,0,v,w)$ near $S$, and hence on $D$ by analytic continuation.

It remains to determine the measure induced on $\mathbb{H}\times\mathbb{D}$ by projection. For fixed $v,w$, the first coordinate satisfies $|z|^2<1-|w|^{4/3}$. For each such $z$ the inequality in the second coordinate is
\[
 |u|^2+\operatorname{Re}(\bar{z}u^2)<y(1-|z|^2).
\]
The real quadratic form on the left has eigenvalues $1+|z|$ and $1-|z|$. The area of the ellipse is consequently $\pi y\sqrt{1-|z|^2}$. The volume of the fiber is
\form{5}{\pi y\int_{|z|^2<1-|w|^{4/3}}\sqrt{1-|z|^2}\,dA(z)=\frac{2\pi^2}{3}y(1-|w|^2).}

For the measure $(1-|w|^2)\,dA(w)$ on $\mathbb{D}$, the monomials form a complete orthogonal system, and the squared norm of $w^k$ is $\pi/((k+1)(k+2))$. The diagonal kernel is therefore
\[
 \frac{1}{\pi}\sum_{k\geq 0}(k+1)(k+2)|w|^{2k}=\frac{2}{\pi(1-|w|^2)^3}.
\]
On $\mathbb{H}$ with measure $y\,dA(v)$ the diagonal kernel is $1/(2\pi y^3)$. Indeed the substitution $v=i(1+\xi)/(1-\xi)$ transforms this measure into
\[
 \frac{4(1-|\xi|^2)}{|1-\xi|^6}\,dA(\xi).
\]
The pullback followed by multiplication by $2/(1-\xi)^3$ is thus unitary onto the weighted disc space. By (5), the product of the two kernels divided by $2\pi^2/3$ gives (3). \qed

\textit{Remark.} The choice of $3/2$ in (1) makes the last factor in (5) linear in $|w|^2$. The two weighted kernels then have the same exponent.
\newpage
\sectiontitle{\S 3. The transformation law and the Ricci tensor}
\statement{Lemma 3}{Every orbit of $\operatorname{Aut}(D)$ meets $S$.}

\dem For $b\in\mathbb{C}$ put
\[
 T_b(z,u,v,w)=\left(z,u+b-z\bar{b},v+i(2\bar{b}u+|b|^2-\bar{b}^2z),w\right).
\]
A direct expansion gives
\[
 F(z,u+b-z\bar{b})-F(z,u)=2\operatorname{Re}(\bar{b}u)+|b|^2-\operatorname{Re}(\bar{b}^2z).
\]
Thus $A$ and $B$ are invariant under $T_b$. This transformation has inverse $T_{-b}$ and complex Jacobian determinant one. At a given point the choice $b=-(u+z\bar{u})/P$ makes the new second coordinate zero.

For $a\in\mathbb{D}$ put
\[
 h=\frac{\sqrt{1-|a|^2}}{1-\bar{a}z},\qquad z'=\frac{z-a}{1-\bar{a}z}.
\]
Choose the holomorphic power $h^{3/2}$ which is positive at zero and set
\[
 L_a(z,u,v,w)=\left(z',hu,v-\frac{i\bar{a}u^2}{1-\bar{a}z},h^{3/2}w\right).
\]
The identities
\[
 1-|z'|^2=|h|^2 P,\qquad F(z',hu)=F(z,u)-\operatorname{Re}\left(\frac{\bar{a}u^2}{1-\bar{a}z}\right)
\]
give, since $dz'/dz=h^2$,
\form{6}{A\circ L_a=A,\qquad B\circ L_a=|h|^3B,\qquad |\det L_a'|^2=|h|^9.}
The inverse is obtained by solving successively for $z,u,v,w$. In particular $L_a$ belongs to $\operatorname{Aut}(D)$. After applying $T_b$ as above, take $a=z$. The image belongs to $S$. \qed

\statement{Proposition 2}{On $D$ one has}
\form{7}{K_D=\frac{3}{2\pi^4 A^3 B^3},\qquad \det(g_{j\bar{k}})=\frac{81\pi^4}{4}K_D.}
\dem The first equality holds on $S$ by Proposition 1. Its two sides obey the same transformation law under $T_b$ and $L_a$, by (6) and the equality $K_D=|\det f'|^2(K_D\circ f)$ for $f\in\operatorname{Aut}(D)$. Lemma 3 and its proof give the assertion everywhere.

Take $g_{j\bar{k}}=\partial_j\partial_{\bar{k}}\log K_D$. On $S$, put $q=1-|w|^2$. Differentiating (7) in the order $z,u,v,w$ gives
\form{8}{g_{(0,0,v,w)}=\operatorname{diag}\left(\frac{9}{2q},\frac{3}{y},\frac{3}{4y^2},\frac{3}{q^2}\right).}
The determinant is $243/(8y^3q^3)$. As $\det g/K_D$ is invariant under every automorphism, the second equality in (7) follows from Lemma 3. \qed

\textit{Corollary.} The Ricci tensor is $-\partial\bar{\partial}\log\det g=-g$.
\newpage
\sectiontitle{\S 4. The curvature operator}
Our convention for the curvature tensor is
\form{9}{R_{i\bar{j}k\bar{l}}=-\partial_i\partial_{\bar{j}}g_{k\bar{l}}+\sum_{\alpha,\beta}g^{\alpha\bar{\beta}}(\partial_i g_{k\bar{\beta}})(\partial_{\bar{j}}g_{\alpha\bar{l}}).}
For $p\in D$, give $E_p=\operatorname{Sym}^2 T_p^{1,0}D$ the metric induced by the tensor product and write $X\odot Z=(X\otimes Z+Z\otimes X)/2$. The K\"ahler symmetries define the Hermitian operator $\mathcal{R}_p$ by
\[
 \langle\mathcal{R}_p(X\odot Z),Y\odot W\rangle=R_p(X,\bar{Y},Z,\bar{W}).
\]
Here Hermitian products are linear in the first variable. Every holomorphic isometry intertwines the operators at corresponding points.

\statement{Proposition 3}{For $0\leq r<1$ put $p_r=(0,0,i,r)$. An eigenvalue of $\mathcal{R}_{p_r}$ is}
\form{10}{\lambda(r)=-\frac{4+2r^2}{9}.}

\dem The circle (4) fixes $p_r$. The weights of its representation on the tangent space are $2,1,0,0$. The weight-four subspace of $E_{p_r}$ is therefore the line generated by $\partial_z\odot\partial_z$. The operator $\mathcal{R}_{p_r}$ commutes with the circle and acts on this line by the scalar
\[
 \frac{R_{z\bar{z}z\bar{z}}(p_r)}{g_{z\bar{z}}(p_r)^2}.
\]
It is essential here that this scalar is an eigenvalue. Variation of sectional curvature with the choice of direction alone would give no obstruction to homogeneity.

The potential $\varphi=-3\log A-3\log B$ is invariant under (4). In coordinates centered at $p_r$, each monomial $z^2\overline{\delta x_j}$ has weight $4-m_j>0$, where $m_j$ is the weight of the $j$-th coordinate. Consequently $\partial_z g_{z\bar{j}}(p_r)=0$ for every $j$, and the second term of (9) vanishes for this component.

Set $t=|z|^2$ and $q=1-r^2$. On the line $(z,0,i,r)$ the potential is
\[
 -3\log\left((1-t)^{3/2}-r^2\right)=-3\log q+\frac{9}{2q}t+\frac{9(3-q)}{8q^2}t^2+O(t^3).
\]
Since $\partial_z^2\partial_{\bar{z}}^2(t^2)=4$, it follows that
\[
 R_{z\bar{z}z\bar{z}}(p_r)=-\frac{9(3-q)}{2q^2},\qquad g_{z\bar{z}}(p_r)=\frac{9}{2q}.
\]
Their indicated quotient gives (10). \qed

\textit{End of the proof of the theorem.} If the group were transitive, the spectrum would be independent of the point. Since $\dim_{\mathbb{C}}E_p=10$, this spectrum contains at most ten distinct numbers. Formula (10) supplies infinitely many distinct values. Thus $D$, and hence $\Omega$, is nonhomogeneous. \qed
\newpage
\sectiontitle{\S 5. A comparison at two points}
The obstruction admits a finite calculation. For $X,Y\in T^{1,0}_pD$ define
\[
 Q_p(X,\bar{Y})=2R_p(X,\bar{Y},X,\bar{Y})+g_p(X,\bar{Y})^2.
\]
The existence of a nonzero $X$ for which $Q_p(X,\bar{Y})=0$ for every $Y$ is invariant under holomorphic isometries.

\statement{Proposition 4}{This condition holds at $p_{1/2}$ and fails at $p_0$.}
\dem At $p_{1/2}$ the line of weight four has eigenvalue $-1/2$. Pairing its generator with $Y\odot Y$ proves the assertion with $X=\partial_z$.

At $p_0$, take coordinates $(z,u,s,w)$ with $s=(v-i)/(2i)$. Then $y=1+s+\bar{s}$. Write $X=(a,b,c,d)$ in these coordinates and let $e_j$ denote the coordinate vectors. Substitution in (9) gives
\form{11}{Q_{p_0}(X,\bar{e}_z)=\frac{9}{4} a^2,\qquad Q_{p_0}(X,\bar{e}_u)=b^2+12ac,}
\[
 Q_{p_0}(X,\bar{e}_s)=-3c^2,\qquad Q_{p_0}(X,\bar{e}_w)=-3d^2.
\]
Their simultaneous vanishing implies $X=0$. \qed

\textit{Details of the calculation.} Use two independent indeterminates $t,\tau$ for the holomorphic increment $tX$ and the antiholomorphic increment $\tau L$, where $L=(\alpha,\beta,\gamma,\delta)$. Let $C_{jk}(X,L)$ denote the coefficient of $t^j\tau^k$ in $\varphi$. Modulo the ideal $(t^3,\tau^3)$, at $p_r$ one has
\[
 A=1+ct+\gamma\tau-b\beta t\tau-\frac{b^2\alpha}{2}t^2\tau-\frac{a\beta^2}{2}t\tau^2-a\alpha b\beta t^2\tau^2,
\]
\[
 B=q-r(dt+\delta\tau)-\left(\frac{3}{2} a\alpha+d\delta\right)t\tau+\frac{3}{8} a^2\alpha^2 t^2\tau^2.
\]
Use the logarithm through degree four on $A$ and $B/q$. If $G_j$ denote the diagonal entries $9/(2q),3,3,3/q^2$ in these coordinates, then (9) reads
\form{12}{R(X,L,X,L)=-4C_{22}(X,L)+4\sum_j G_j^{-1}C_{21}(X,e_j)C_{12}(e_j,L).}
Taking $r=0$ and $L=e_j$ gives (11).

\textit{Scope of the formal verification.} The accompanying Lean file checks the algebraic identities for the domain, the determinant and the Taylor calculation. Its theorem \emph{noTransport} excludes an identification of the two resulting pairs of metric and curvature tensors. Integration, the Bergman space arguments, completeness and the geometric interpretation are treated in the text only.

\sectiontitle{References}
\refitem{1}{C.-Y. Hsiao, X. Huang and X. Li, \emph{Localization of Bergman Kernels and the Cheng--Yau Conjecture on Real Analytic Pseudoconvex Domains}, arXiv:2604.05542.}
\refitem{2}{R. Mossa, \emph{Bergman--Einstein Rigidity for Hartogs Domains over Bounded Homogeneous Domains}, arXiv:2604.15880.}
\end{document}